\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amsfonts,amssymb,mathtools,booktabs,needspace}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.2in,textheight=9in,centering]{geometry}
\usepackage[hidelinks,pdfencoding=auto,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Automaticity and Arithmetic Obstructions for the Ising Susceptibility in Arbitrary Dimension},
  pdfauthor={Ce Shen},
  pdfsubject={High-temperature series and finite automata on hypercubic lattices},
  pdfkeywords={Ising model, susceptibility, automatic sequences, congruences, Artin--Schreier extensions}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\ind}{\mathbf 1}
\newcommand{\avg}[1]{\langle #1\rangle}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\val}{\nu_2}
\newcommand{\ax}{e_1}
\newcommand{\ex}{e_2}
\newcommand{\spop}{\operatorname{s}_2}
\newcommand{\AS}{\mathcal P}
\makeatletter
\renewcommand{\@setauthors}{%
  \begin{center}
    {\small\scshape\authors\par}
    \vspace{4pt}
    \footnotesize
    \def\address##1##2{##2\par}
    \def\email##1##2{\href{mailto:##2}{\texttt{##2}}\par}
    \addresses
  \end{center}
  \global\let\addresses\@empty
}
\makeatother

\title[Arithmetic of the Ising susceptibility]{Automaticity and Arithmetic Obstructions\\ for the Ising Susceptibility in Arbitrary Dimension}
\author[Ce Shen]{\href{https://orcid.org/0000-0002-3549-1757}{Ce Shen}}
\address{Beijing Institute of Mathematical Sciences and Applications (BIMSA)\\
  Huairou District, Beijing 101408, China}
\email{shence@bimsa.cn}
\date{December 21, 2026}

\begin{document}
\begin{abstract}
For every $d,r\ge1$, a finite automaton reads the binary index of
a high-temperature coefficient of the Ising susceptibility on $\Z^d$
and returns that coefficient modulo $2^r$. The proof reduces fixed
spin correlations to rational constant terms at each precision.
For $d\ge2$ the first nonperiodic binary digit has weight
$2^{2+\val(d(d-1))}$, where $\val$ is the valuation at two.

For the simple cubic lattice, reduction modulo $32$ yields a
noncyclic extension of degree eight and genus 25 in characteristic
two. If a nonzero integer power of the susceptibility or its logarithmic
derivative is algebraic, the corresponding function field in
characteristic zero has degree at least eight and genus at least 25.
\end{abstract}
\maketitle

\section{Introduction and main results}
The high-temperature expansion of the simple cubic susceptibility
in $v=\tanh K$ begins \cite{FA}
\[
 \chi_3(v)=1+6v+30v^2+150v^3+726v^4+3510v^5+\cdots .
\]
All displayed positive-degree coefficients are $6$ modulo $8$.
This persists at all positive orders. Modulo $16$ a nonperiodic sequence
appears, yet a finite automaton can compute it. Modulo $32$ another
digit encodes a restriction on the algebraic curves that could
carry $\chi_3$. We first explain which parts of this phenomenon
hold in every dimension.

For spins $\sigma_x=\pm1$ on $\Z^d$ use the finite-volume weight
$\exp(K\sum_{\langle x,y\rangle}\sigma_x\sigma_y+h\sum_x\sigma_x)$
with one term per undirected nearest-neighbour bond. Put
$v=\tanh K$, $t=\tanh h$. We study the formal series
\[
 \chi_d(v)=\left.\sum_{x\in\Z^d}\avg{\sigma_0\sigma_x}\right|_{h=0}
     \in 1+v\Z[[v]],\qquad \chi_0=1.
\]
Including the origin gives $\chi_1=(1+v)/(1-v)$. We work
coefficientwise, using the finite-volume definition in Section~\ref{local}.

\subsection{Automaticity in arbitrary dimension}
Guttmann and Maillard \cite{GM} studied automata for the square lattice.
Li, Li, Qi and Sun \cite[Sections 6.6 and 8.3]{LL2} give a moment
formula for the cubic susceptibility. A sequence is \emph{$2$-automatic}
if a finite automaton outputs its $n$th term on reading the binary
digits of $n$. We read low digits first, padding the shorter of
two inputs with zeros.

\begin{theorem}[Automaticity]\label{auto}
For all integers $d,r\ge1$, the sequence $([v^n]\chi_d\bmod 2^r)_{n\ge0}$
is $2$-automatic. More generally, for any fixed spin product,
the coefficients in $v,t$ of its expectation modulo $2^r$ are
jointly $2$-automatic.
\end{theorem}

\subsection{Which digit first loses periodicity?}
Guttmann and Maillard \cite[(35)--(38)]{GM} conjectured the
square-lattice pattern in the variable $\sinh(2K)/2$.
Section~\ref{sec:gm} gives the change of variables. To compare
dimensions we use the same series $U$ for all $d\ge2$.
Write $\val$ for the valuation at two. Let $U\in v\F_2[[v]]$ be the
unique series with $U^2+U=v^2/(1+v)^6$. In congruences over the integers
choose its coefficient representatives in $\{0,1\}$.

\begin{theorem}[Dimension differences]\label{dim}
For every $d\ge1$,
\[
  \delta_d:=\sum_{j=0}^d(-1)^{d-j}\binom dj\chi_j
            \ \in\ 2^{d+\val(d!)}\Z[[v]] .
\]
For $d\ge2$ and $e=\val(d(d-1))$,
\[
 \chi_d\equiv1+\frac{2dv}{1-v}+4d(d-1)U\pmod{2^{e+3}}.
\]
\end{theorem}

It follows that $\chi_d$ is nonrational for $d\ge2$.
Indeed, Section~\ref{burn} shows that $U$ is nonrational over
$\F_2(v)$, so the first nonperiodic digit has weight $2^{e+2}$.
For $d=3$ this weight is $8$. The series $U$ has only even powers.
Writing $U=\sum_{m\ge1}u_m v^{2m}$, we obtain the following rule
in Section~\ref{burn}. If $m=2^s b$ with $b$ odd, then
\[
 u_m\equiv (b-1)/2+\ind_{\{s=0\}}\pmod 2.
\]
For instance $u_1=1$, $u_2=0$, and $u_3=0$. The cubic coefficients
at degrees $2,4,6$ are consequently $14,6,6$ modulo $16$.

\subsection{The cubic obstruction}
Put $\chi=\chi_3$. Theorem~\ref{dim} gives
$\chi\equiv3\chi_2-3\chi_1+1\pmod{16}$. Modulo $32$ this fails
already at degree three, since $150-3\cdot36+3\cdot2=48$.
The next theorem uses the additional information in that digit.

\begin{theorem}[Cubic susceptibility]\label{cubic}
Let $f=\chi^m$ for any $m\in\Z\setminus\{0\}$, or let $f=\chi'/\chi$.
If $f$ is algebraic over $\C(v)$, then
\[
 [\C(v,f):\C(v)]\ge8,\qquad g(\C(v,f))\ge25 .
\]
Thus an irreducible equation of bidegree $(a,b)$ in $(v,f)$ requires
$b\ge8$ and $(a-1)(b-1)\ge25$.
\end{theorem}
Genus means the genus of the smooth projective model.
These finite bounds leave open both transcendence and non-holonomicity
of $\chi$.

\subsection{Proof strategy and relation to earlier work}
High-temperature enumerations include the general-dimensional
series of Butera and Pernici \cite{BP} and the cubic data of
Fujiwara and Arisue \cite{FA}. For questions of differential
algebraicity on the square lattice see Guttmann, Jensen, Maillard
and Pantone \cite{GJMP}.

\emph{Arbitrary dimension.}
Section~\ref{local} proves Theorem~\ref{auto} from the conditional
spin identity of Callen and Suzuki \cite{Callen,Suzuki}, related
to the spin-flip equations of the lattice bootstrap \cite{Cho}.
Its nonlinear coefficients vanish modulo two. After inversion
of the linear part, each step shortens a spin list or reduces
the precision required. This produces rational constant terms,
to which we apply the Cartier method of Rowland and Yassawi
\cite{RY}. Section~\ref{sec:moments} applies the result to the
transformed moments of \cite{LL2}. Section~\ref{burn} proves
Theorem~\ref{dim} by counting fixed configurations under signed
coordinate permutations and evaluating the square-lattice term.

\emph{The cubic lattice.}
Li et al.\ \cite[Section 4 and Appendix G]{LL} use normalized
Hasse derivatives and a cyclic Igusa tower for the zero-field
partition function per site. The susceptibility involves a
second field derivative of the pressure. Here we obtain a
$C_4\times C_2$ extension over $\overline{\F}_2(v)$, which cannot be
a subextension of a cyclic level over the same base. Sections
\ref{sec:axis}--\ref{sec:walk} compute the required congruences.
Sections~\ref{sec:carry} and \ref{sec:genus} use them to prove
Theorem~\ref{cubic}. For the logarithmic derivative we use
the Gauss criterion of Delaygue and Rivoal \cite{DR}.

\section{Automaticity from a local spin identity}\label{local}
We prove Theorem~\ref{auto} in three steps. First we isolate the
part of a conditional mean that survives modulo two. Next we solve
for that linear part by convolution. Finally we encode the finitely
many remaining sums as a constant term and apply binary digit operators.

\subsection{The graph expansion}
On a free box or torus write $F$ for an edge subset and $\partial F$
for its set of odd-degree vertices. Expand each bond factor as
$\cosh K(1+v\sigma_x\sigma_y)$ and each field factor as
$\cosh h(1+t\sigma_x)$. Summing the spins keeps even multiplicities.
The finite-volume high-temperature expansion for a list of sites $A$ is
\[
 \langle\sigma_A\rangle=
 \frac{\sum_F v^{|F|}t^{|\partial F\triangle A_{\rm odd}|}}
      {\sum_F v^{|F|}t^{|\partial F|}},\qquad
 \sigma_A=\prod_{a\in A}\sigma_a.
\]
Here $A_{\rm odd}$ retains labels occurring an odd number of times.
The coefficients are integral polynomials in $t$. Giving each edge its
own variable shows that a monomial vanishes if a component of its edge
support misses $A$, by factorization when the other edges are set to
zero. This proves stabilization in increasing free boxes, or large tori,
for fixed order and fixed sites. At zero field the coefficients of the
two-point function through order $n$ vanish at distances exceeding $n$.
Differentiating the magnetization at $t=0$ gives $\chi_d$.

\subsection{Conditioning a single spin}
Use the group ring of $2d$ commuting neighbours $s_i$ with $s_i^2=1$.
Write $F=\prod_i(1+vs_i)=E+O$ for the split by even and odd powers of
$v$. The conditional mean of the central spin is
\[
 T=\frac{O+tE}{E+tO}=c_0+c_1\sum_i s_i+R,\qquad
 1-T^2=b_0+B.
\]
Here $R$ uses subsets of size at least two and $B$ all nonempty
subsets. The coefficients are rational with integral polynomial numerator and
denominator, the latter equal to one at $v=0$, by multiplication matrices and
the adjugate. In particular $c_1(0,t)=0$.

\begin{lemma}\label{even}
Both $R$ and $B$ vanish modulo 2. In fact
\[
 T\equiv t+(1+t^2)\frac{v}{1+v^2}\sum_i s_i\pmod2.
\]
\end{lemma}
\begin{proof}
In characteristic two, $O=v\partial_v F$ and
$Y=O/F=\sum_i vs_i/(1+vs_i)=v\sum_i s_i/(1+v^2)$ because there
are $2d$ neighbours. Thus $Y^2=0$, $O/E=Y/(1+Y)=Y$ and
$T=(t+Y)/(1+tY)$. This also gives $T^2=t^2$ modulo two.
All statements concern spin monomials before taking expectations.
\end{proof}

\subsection{A finite recursion at each precision}\label{rec}
Fix a list $A=(a_1,\ldots,a_l)$ and write
$g_A(x)=\langle\sigma_x\sigma_A\rangle$. Denote nearest-neighbour
adjacency by $J$. For a nonempty index set $I$ let $A_I$ mean $A$ with
just the occurrence $\min I$ removed. With $R_x,B_x$ at site $x$,
\[
\begin{aligned}
 (1-c_1J)g_A(x)
 &=c_0\langle\sigma_A\rangle+\langle R_x\sigma_A\rangle\\
 &\quad+\sum_{\varnothing\ne I\subseteq[l]}(-2)^{|I|-1}
 \prod_{i\in I}\ind_{\{x=a_i\}}
 \langle(b_0+B_x)\sigma_{A_I}\rangle .
\end{aligned}
\]
Indeed, replacing $\sigma_x$ by $T_x$ is exact if $x$ has even
multiplicity in $A$. For odd multiplicity the correction is
$1-T_x^2$ times the remaining spin product. With $m$ coincidences the
indicator sum is $(1-(-1)^m)/2$. This avoids case distinctions for
labels introduced later by the recursion.

\subsection{From correlations to rational constant terms}
Invert $1-c_1J$ by convolution. Its kernel at $z\in\Z^d$ is
\[
 \CT_{\boldsymbol u}\frac{\boldsymbol u^{-z}}
 {1-c_1\sum_{i=1}^d(u_i+u_i^{-1})}.
\]
Each convolution uses a new displacement. Only displacements of
$\ell^1$ norm at most $n$ contribute through order $n$ in $v$.
Modulo $2^r$ the $R_x$ and $B_x$ terms cost at least one bit of
precision. The other terms remove at least one spin. A branch starting
with $m$ spins therefore needs at most $m+2d(r-1)$ convolutions before
it terminates or its next term can be discarded. Indeed a precision
loss increases the number of spins by at most $2d-1$ and can happen
at most $r-1$ times on a surviving branch. The empty product has
expectation one.

All test equalities are affine integer equalities in the displacements.
Encode each vector equality $w=0$ by $\CT_{\boldsymbol z}\boldsymbol z^w$.
The displacement sums now evaluate each kernel generating function at
Laurent monomials in the test variables. Combining the finitely many terms over a common denominator gives
\begin{equation}\label{eq:ct}
 \avg{\sigma_A}\equiv\CT_{\boldsymbol z}
 \frac{P(v,t,\boldsymbol z)}{D(v,t,\boldsymbol z)}
 \pmod {2^r},\qquad D(0,t,\boldsymbol z)=1 .
\end{equation}
Here $P,D$ are polynomials in $v,t$ with coefficients in the ring of
integral Laurent polynomials in $\boldsymbol z$. Taking the coefficient
of $t$ in the one-spin expression gives the same conclusion for $\chi_d$.

\subsection{Cartier operators}
For a multi-index $e$ of zeros and ones let $\Lambda_e$ keep
coefficients at exponents $2n+e$ and move them to $n$, allowing signed
Laurent indices. Write $s=2^{r-1}$. The binomial theorem gives
$D^{2s}\equiv D(\boldsymbol x^2)^s\bmod 2^r$ for all variables together.
Hence
\[
 \Lambda_e(C/D^s)\equiv \Lambda_e(CD^s)/D^s\pmod{2^r}.
\]
Start with $C=PD^{s-1}$ in \eqref{eq:ct}. If the maximum absolute exponent of $D$ is $b$,
a numerator bound $L$ becomes at most $(L+sb+1)/2$. Only finitely
many numerators occur modulo $2^r$. Using zero digits for the Laurent
indices computes constant terms. This proves automaticity by reading
binary digits from the least significant end, including for joint
$(v,t)$ coefficients. The final output is the constant coefficient of the resulting
numerator, since $D(0,t,\boldsymbol z)=1$. This completes the proof
of Theorem~\ref{auto}.\qed

\subsection{Application to the moments of Li, Li, Qi and Sun}\label{sec:moments}
Write $M=\langle\sigma_0\rangle$, $w=1-t^2$ and
$y=e^{-4K}=((1-v)/(1+v))^2$. Li, Li, Qi and Sun
\cite[(6.35)--(6.36), (7.6) and (8.15)]{LL2} give, in our variables,
\[
 \frac{M}{t}=1+\sum_{j\ge1}m_j(y)w^j,\qquad
 m_j(y)=2\left(\frac{1-y}{4}\right)^j\mathrm{Pal}_j(y).
\]
Here $(1-y)/4=v/(1+v)^2$, so $m_j(y(v))$ has order at least $j$.
Setting $w=1$ is thus valid coefficientwise and gives $\chi_3$.
The moment formula computes any finite truncation. Theorem~\ref{auto}
also gives one automaton at each precision for the entire array
\[
 \big([v^n]m_j(y(v))\bmod 2^r\big)_{n,j\ge0},\qquad m_0=1.
\]
Indeed, apply \eqref{eq:ct} to $M$ and multiply numerator and
denominator by $D(v,-t,\boldsymbol z)$. The denominator is even
in $t$. Keep only odd powers in the numerator, since $M$ is odd,
and divide these terms by $t$. This uses no division by two.
Substitute $t^2=1-w$ in the two even polynomials. The denominator
is still one at $v=0$, so the same Cartier argument applies in $v,w$.
This assertion concerns the transformed moments, without removing
their prefactors.

\section{The first nonperiodic digit in every dimension}\label{burn}
To prove Theorem~\ref{dim}, we separate two issues. The symmetry group
of the lattice controls the divisibility of differences in $d$.
A calculation in dimension two then supplies the same binary series
$U$ for every $d\ge2$.

\subsection{Signed coordinate permutations}
Recall that $\chi_0=1$ and $\delta_d=\sum_{j=0}^d(-1)^{d-j}\binom dj\chi_j$.
We claim
\[
 2^{d+\val(d!)}\mid\delta_d\qquad(d\ge1).
\]
First use centred free cubes of the same side in each dimension.
Let $G$ be a Sylow 2-subgroup of the signed permutation group. For
$g\in G$ let $r(g)$ count the axes fixed pointwise. Replace each
edge-set count in the susceptibility numerator and denominator by
the corresponding finite $G$-set, retaining the endpoint in the
numerator. For example, writing the denominator as $1+P$, take its inverse
as $\sum_{\ell\ge0}(-1)^\ell P^\ell$ in the ring of virtual finite
$G$-sets. Only finitely many terms matter at any fixed degree.
Compute the quotient formally, using disjoint union,
formal subtraction and Cartesian product. This is valid since the
denominator starts with a single fixed point.

Counting $g$-fixed objects is a ring homomorphism. In a fixed edge
set, nonfixed edge orbits have even size and contribute even degree
at each fixed vertex. Edges with ends exchanged are disjoint from
fixed vertices. Thus the constraints off the fixed graph give a
common factor, as do fixed components away from the origin. The
origin component is exactly the $r(g)$-dimensional cube. Other
components cannot contain a lone source. The fixed count of the
quotient is therefore $\chi_{r(g)}$.

By orbit counting, $|G|^{-1}\sum_g\chi_{r(g)}$ has integer coefficients.
Expand $\chi_r=\sum_{j=0}^r\binom rj\delta_j$. The multiplier of
$\delta_j$ in the average is the sum over $G$-orbits of $j$-subsets
of coordinate axes of $1/|H|$, where $H$ is the signed action of the
setwise stabilizer on those $j$ axes. Indeed the kernel of this action
fixes all chosen positive directions. Each $|H|$ divides
$2^{j+\val(j!)}$. At $j=d$ the multiplier is $1/|G|$. Induction gives
the asserted divisibility, since $|G|=2^{d+\val(d!)}$. Stabilization gives it on the infinite lattice.

\subsection{Two points modulo four}
Write $G(x)=\langle\sigma_0\sigma_x\rangle$ in dimension two. At $t=0$
the conditional mean on four neighbours is
\[
 T=a\sum_i s_i+b\sum_{i<j<k}s_is_js_k,\qquad
 b=\frac{-2v^3}{(1+6v^2+v^4)(1+v^2)},\quad
 a=b+\frac{v}{1+v^2}.
\]
This follows by testing four and three positive spins. Modulo two a
four-point function equals the sum of the three products of two-point
functions. To see this use Section~\ref{rec} at precision one with three labels.
The source term is the sum over the three single coincidences of the
remaining pair expectation, since $b_0=1$ modulo two. The inverse
kernel is exactly $G$ by the same identity with one label.

Reflection fixing a coordinate axis gives $G(2e_1)\equiv v^2\bmod2$
by the fixed-count argument with two fixed endpoints and the unique
chain path. Among any three neighbours of the origin there is one
opposite pair and two equal-distance diagonal pairs. Thus after
pairing, the triple sum against $\sigma_x$ is $v^2(JG)(x)$ modulo two.
For $x\ne0$ we have
\[
 G(x)\equiv(a+bv^2)(JG)(x)
 \equiv\frac{v}{1+3v^2}(JG)(x)\pmod4.
\]
At $x=0$, $(JG)(0)=4G(e_1)$ and $G(0)=1$. Consequently
\[
 G\equiv W=(1-v^2)(1+3v^2-vJ)^{-1}\ind_{\{0\}}\pmod4 .
\]

\subsection{An elliptic curve in the binary digits}
Every nonzero square-lattice orbit under quarter turns has size four.
Consequently
\[
 \chi_2\equiv1+\frac{1+v}{1-3v}-W(0)\pmod {16},\qquad
 W(0)=\frac{1-v^2}{1+3v^2}\sum_{k\ge0}\binom{2k}{k}^{\!2}Z^k,\quad
 Z=\frac{v^2}{(1+3v^2)^2}.
\]
Away from zero, each orbit contributes a multiple of 16 to the sum
of $G-W$. Use $G(0)=1$ and sum the resolvent for the first formula.
For the second, expand the resolvent and count closed walks
of length $2k$ on the square lattice. The two diagonal
coordinates take independent steps $\pm1$. The valuation of
$\binom{2k}{k}$ is the binary digit sum of $k$ by Legendre's formula.
Thus the inner series reduces to $1+4\sum_{i\ge0}Z^{2^i}\bmod16$.

Put $X=v^2/(1-v^2)$. Then $Z\equiv X+X^2\bmod4$, and
\[
 \sum_{i\ge0}Z^{2^i}\equiv X+2L\pmod4,\qquad
 L=\sum_{i\ge0}\big(X^{2\cdot 2^i}+X^{3\cdot 2^i}\big).
\]
In expanding $(X+X^2)^{2^i}$ for $i\ge1$ only the endpoints and the
middle term survive modulo four, the latter with coefficient two.
Since the prefactor is $1/(1+4X)$, $W(0)\equiv1+8L\bmod16$.
Using $\chi_1=(1+v)/(1-v)$ gives
$\delta_2\equiv8U\bmod16$, with $U=X+L\bmod2$. Therefore for $d\ge2$,
$e=\val(d(d-1))$,
\[
 \chi_d\equiv1+\frac{2dv}{1-v}+4d(d-1)U\pmod {2^{e+3}} .
\]
Here $\binom dj\,j!=d(d-1)\cdots(d-j+1)$, so the $j\ge3$ terms
$\binom dj\delta_j$ are divisible by $2^{e+j}$.
This proves Theorem~\ref{dim}.\qed

\subsection{The residual equation}
Over $\F_2$ the series satisfies
\[
 U^2+U=X^3+X=\frac{v^2}{(1+v)^6}.
\]
With $w=1/(1+v)$ and $Y=U+w^2+w^3$, this is $Y^2+Y=w^2+w^3$,
a smooth plane cubic after homogenization. The right side has a pole
of odd order at infinity, impossible for a rational $Y^2+Y$.
Taking coefficients gives $u_m=\ind_{\{2\mid m\}}u_{m/2}+
\binom{m+1}{2}\bmod2$ in $U=\sum u_mv^{2m}$, where the first summand is interpreted as zero for odd $m$.
Writing $m=2^s b$ with $b$ odd gives
$u_m\equiv(b-1)/2+\ind_{\{s=0\}}\pmod2$ by iteration.
For the coefficient formula observe that
$v^2/(1+v)^6=v^2/(1+v^2)^3$ in characteristic two.
A sequence over a finite field is eventually periodic precisely when
its generating series is rational. Hence the indicated digit cannot
be eventually periodic. To deduce nonrationality of $\chi_d$, subtract
the rational part and divide by $4d(d-1)$. This gives a series integral
at two reducing to $U$. Any rational representation would descend to
$\Q(v)$ by linear algebra, since its equations have rational entries.
After clearing denominators and removing the common power of two,
the denominator cannot reduce to zero, as then so would the numerator.
This would make $U$ rational, a contradiction.

\subsection{Comparison with Guttmann and Maillard}\label{sec:gm}
To check the normalization against \cite[(34)--(38)]{GM}, write
$x=x(v)=\sinh(2K)/2=v/(1-v^2)$.
Their formula for $d=2$ reads
\[
 F(v):=\frac{\chi_2(v)-1}{4}\equiv S(x(v))\pmod4,\qquad
 S(x)=x+3\sum_{i\ge1}x^{2^i}.
\]
Indeed $F(v)\equiv v/(1-v)+2U(v)\bmod4$, so
\[
 F(v)-F(v^2)\equiv x(v)+\frac{2v^2}{(1+v)^6}\pmod4 .
\]
On the other hand $S(x)-S(x^2)\equiv x+2x^2\bmod4$ and
$S'(x)\equiv1\bmod2$. Since
\[
 x(v)^2-x(v^2)=\frac{2v^4}{(1-v^2)(1-v^4)},
\]
the difference $S(x(v))-S(x(v^2))$ is congruent modulo four to
$x(v)+2x(v)^2+2v^4/(1+v)^6$, the same expression as above.
Iteration of $v\mapsto v^2$ proves the claim since both series have
zero constant term. Reduction modulo two gives the other lacunary
identity. No assertion about truncation of form factors is needed.

\subsection{A consequence for rational approximation}
Let $R=1+6v/(1-v)$ and $A=(\chi-R)/8$, which reduces to $U$.
If $f,g\in\Q[v]$ have degree at most $d$, $g\ne0$, then
\[
 \operatorname{ord}_0(g\chi-f)\le 2d+8 .
\]
Rewrite $(1-v)(g\chi-f)$ up to a nonzero rational scalar as $bA-a$, using
integer polynomials $a,b$ of degree at most $d+1$, by normalizing jointly to primitive coefficients.
This preserves the order $N$. Modulo two the polynomial
\[
 (1+v)^6(a^2+ab)+v^2b^2
\]
vanishes to order at least $N$ by the equation for $U$. It is nonzero by the
irrationality of $U$, including when only $a$ survives reduction.
The degree bound proves the assertion. The same bound holds over
$\C$ since the linear constraints on coefficients are rational.

\section{The cubic correction on the coordinate axes}\label{sec:axis}
The proof of Theorem~\ref{cubic} has a combinatorial part and a
function-field part. Compare the two-point function with the
generating function of walks without immediate reversals. They
agree modulo four. After summation modulo $32$, only two corrections
remain, one at the origin and one on the axes.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Sections & Output used in the proof of Theorem~\ref{cubic}\\
\midrule
\ref{sec:axis}--\ref{sec:sum} & Reduction \eqref{eq:chi32} and axial correction $D$ in \eqref{eq:axis}\\
\ref{sec:walk} & Return series $W_3[0]$ in \eqref{eq:return}\\
\ref{sec:carry} & Two generators over the elliptic residue field\\
\ref{sec:genus} & Degree and genus bounds in characteristic zero\\
\bottomrule
\end{tabular}
\end{center}
The field argument starts in Section~\ref{sec:carry}. Its inputs
are the three formulas in the table and the congruence of
Theorem~\ref{dim}.

\subsection{The comparison walk}
Throughout the cubic computation put
\[
 q=\frac{v}{1+v^2},\qquad X=\frac{v^2}{1-v^2},\qquad
 Y=X+X^2,\qquad c=X^2+X^3 .
\]
Write $\bar L$ for the reduction of the integer series $L$ in
Section~\ref{burn}. In characteristic two we sometimes suppress
bars. The magnetic field is now zero. From here on $t$ denotes
an auxiliary generating variable.

Use $g_d(x)=\langle\sigma_0\sigma_x\rangle$ on $\Z^d$ and adjacency
$\mathcal A$. Write $g_d[n]=g_d(n\ax)$. The generating function of
walks without immediate reversals (see also \cite{NB}) is
\[
 W_d=(1-v^2)(1+(2d-1)v^2-v\mathcal A)^{-1}\ind_{\{0\}}.
\]
Indeed a forbidden last reversal contributes $2d$ choices at length
two and $2d-1$ later. Write $W_d[n]$ similarly.
We use the fixed-count argument of Section~\ref{burn} in centred free
cubes, then stabilize each coefficient. When a group of order a power
of two acts on the box, count fixed edge sets separately in numerator
and denominator, dividing as formal series. The average of the resulting
quotients is integral by orbit counting applied to the geometric inverse
expansion. Each nonfixed edge orbit contributes even degree at fixed
vertices, so cancels from the quotient if all sources are fixed. For
walks the same count simply retains walks in the fixed graph.

\subsection{Two-point congruences}
Reflection gives $g_2[n]\equiv W_2[n]\equiv v^{|n|}\bmod2$.
Signed permutations of the two transverse directions have $1,2,5$
elements fixing respectively two, one, zero of them pointwise. Thus
\[
 g_3[n]+2g_2[n]+5v^{|n|}\equiv0\pmod8,
\]
and likewise for $W$. In particular $g_3[n]\equiv v^{|n|}\bmod4$.
Section~\ref{burn} gives $g_2\equiv W_2\bmod4$ and
$W_2[0]\equiv1+8L\bmod16$. Hence
\[
 d_n=(g_3[n]-W_3[n])/8\bmod2
\]
is defined. At zero, the group of all sign changes and the swap of the
first two axes has $1,3,7,5$ elements fixing $3,2,1,0$ axes pointwise.
Thus $W_3[0]+3W_2[0]+12\equiv0\bmod16$, and $d_0=\bar L$.

\subsection{The cubic conditional mean}
On six neighbours write the conditional central mean as
$a e_1(s)+b e_3(s)+c e_5(s)$, with $e_j(s)$ elementary symmetric
polynomials of their spins. Evaluating at six, five and four positive
spins gives
\[
 c\equiv0,\quad a+2v^2 b\equiv v/(1+5v^2)\pmod {16},
 \qquad b/2\equiv q^3\pmod2 .
\]
For example, put $D=(1+v^2)(1+6v^2+v^4)(1+14v^2+v^4)$. Then
\[
 \begin{aligned}
 aD&=v(1+16v^2+46v^4+16v^6+v^8),\\
 bD&=-2v^3(1+6v^2+v^4),\qquad cD=16v^5 .
 \end{aligned}
\]
One can verify the formulas over $\Q(v)$ from
\[
 \begin{pmatrix}6&20&6\\4&0&-4\\2&-4&2\end{pmatrix}
 \begin{pmatrix}a\\b\\c\end{pmatrix}=
 \begin{pmatrix}\tanh(6K)\\ \tanh(4K)\\ \tanh(2K)\end{pmatrix}.
\]
In this paragraph $c$ denotes the five-spin coefficient only.

\section{From four spins in space to four spins in a plane}\label{sec:four}
We now derive the axial recurrence used to obtain \eqref{eq:chi32} and \eqref{eq:axis}.
There are two cancellations to track. The pairing terms change the
coefficient of the nearest-neighbour operator. The remaining terms
on an axis reduce to a four-spin problem in a coordinate plane.
For four labels let the paired sum be the sum over the three
pairings of products of two-point functions. Its difference from
the four-spin moment is even. More generally all even moments obey
the pairing rule modulo two, also for repeated labels. Indeed in
the conditional recursion of Section~\ref{rec}, only the
linear term and single coincidences survive modulo two at zero field.
Inverting the linear term pairs the first label with each other label
using kernel $g_d$. Induct on the remaining number of labels.

For $x\ne0$ condition at the origin against $\sigma_x$.
In the cubic triple sum the paired part is
$(2g_3[2]+8g_3(\ax+\ex))(\mathcal A g_3)(x)$, by choosing the
neighbour paired with $x$. Its multiplier is $2v^2\bmod8$. For example, with one fixed neighbour
there are two remaining opposite pairs and eight diagonal pairs.
Subtracting the equation of $W_3$ therefore leaves only the unpaired
differences times $b$, modulo 16, away from the origin.
Consequently $g_3\equiv W_3\bmod4$ everywhere, since at the origin
$1+5v^2-6vg_3[1]\equiv1-v^2\bmod4$.

\subsection{A four-spin difference on the square lattice}
Let
\[
 H_j(n)=\langle\sigma_{n\ax}\sigma_{\ax}\sigma_{\ex}\sigma_{-\ex}\rangle_j,
 \qquad E(n)=\frac{H_2(n)-v^{|n-1|}g_2[2]}2\bmod2.
\]
The numerator is even by pairing, since $g_2(\ax+\ex)$ is even by
interchange of axes. Indeed the two fixed endpoints of the
diagonal lie in different connected components of the fixed graph. The analogous cubic diagonal is even as well.

In three dimensions apply the group of independent flips of coordinates
two and three to $H_3(n)$. Flipping just the third gives $H_2(n)$.
For the two elements reversing $\ex$, the sources $\pm\ex$ are off the
fixed graph. Their contribution is a separate factor $B$ or $C$,
independent of $n$, since the nonfixed edges impose no parity at
fixed vertices. The fixed graph through zero is a plane or a line.
Therefore
\[
 H_3(n)+H_2(n)+B g_2[n-1]+C v^{|n-1|}\equiv0\pmod4 .
\]
Subtract $v^{|n-1|}$ times this formula at $n=1$.
The cubic paired sum is $v^{|n-1|}g_3[2]\bmod4$ by the axial congruences and the even diagonal correlations.
More explicitly, the two cross pairings are equal and each contains
an even diagonal factor, so their sum vanishes modulo four.
Thus half the difference of $H_3(n)$ from its paired sum reduces to
\[
 E(n)+B\,\frac{g_2[n-1]-v^{|n-1|}}2\pmod2 .
\]
The same factor $B$ works for every $n$ because the two sources off the fixed graph are always the same. For each
fixed order use a common box containing all contributing separations. In fact $B\equiv v^2\bmod2$.
The factor is the fixed count for the pair $\pm\ex$ under reversal
of coordinate two. Counting this again modulo two under the other
two coordinate flips reduces the calculation to the axis of the
sources. To see the cancellation explicitly, impose all three flips
on the edge sets in both sums. An edge orbit off this axis contributes
even degree at every axis vertex by the transverse flips. The constraints
away from the axis give the same unit factor in both sums. On the
axis the numerator requires the unique two-edge path, which is preserved
by reversing the axis, and the denominator requires the empty set. Thus we may put
\[
 M_n=(g_2[n]-v^{|n|})/2\bmod2,\qquad E_*(n)=E(n)+v^2M_{n-1}.
\]

\subsection{The axial recurrence}
At $n\ax$, $n\ne0$, the four transverse terms of
$\mathcal A(g_3-W_3)$ cancel modulo 16 by equality and the mod-four
bound. In the conditional triple sum, subtract the paired part.
Each difference is even and $b$ is even. Under quarter-turns about
the axis, an orbit of four therefore vanishes modulo 16. The only
smaller orbits have size two, with one axial neighbour $\pm\ax$ and
an opposite transverse pair. Each orbit contributes twice a four-spin difference $2E_*$ times $b$. Subtracting the walk equation and dividing by eight gives
\[
 d_n+q(d_{n-1}+d_{n+1})=q^3(E_*(n)+E_*(-n))\qquad\text{in }\F_2[[v]] .
\]
All spatial sums here are coefficientwise finite by distance from the
fixed sources.

\subsection{The square-lattice equation}
Put $h_n=g_2(n,1)$ and $b_n=g_2(n,2)$ modulo two. Define
$f_n=v^2+v^4+v^{2|n|}+b_n^2$. Then
\begin{equation}\label{eq:square-source}
 E(n)+q(E(n-1)+E(n+1))=F(n)+\lambda\ind_{\{n=1\}},
 \quad F(n)=qv^2 h_{n-1}+q^2v^{|n-1|}f_n .
\end{equation}
To check this, condition $H_2(n)$ at $n\ax$ for $n\ne1$.
The linear and triple coefficients are $q+\beta,\beta$ with
$\beta/2=q^3\bmod2$ by the square-lattice conditional mean.
The linear axial part with $q$ also propagates $v^{|n-1|}g_2[2]$.
After subtraction and division by two, the two transverse linear
terms give $qv^2h_{n-1}$ by pairing. The axial linear part with
$\beta$ gives $q^2v^{|n-1|}v^2$ since
$v^{|n-2|}+v^{|n|}=v^{|n-1|}/q$ for $n\ne1$.

Triples using just one of the transverse neighbours cancel in pairs.
For a triple with both, apply the six-spin pairing rule. Under transverse
reflection only fixed pairings contribute. The two axial labels must pair
together, and the two transverse pairs can be matched internally, across
or diagonally, giving $v^4+v^{2|n|}+b_n^2$. Summing the two choices of axial neighbour produces the factor
$v^{|n-1|}/q$. The possible defect at $n=1$ is precisely $\lambda$.
This completes \eqref{eq:square-source}.

\subsection{Determination of the missing source}
Over $\F_2$, $K(n)=v^{|n|}$ solves $K(n)+q(K(n-1)+K(n+1))=\ind_{\{n=0\}}$. This inverts the left operator in \eqref{eq:square-source}.
Since $E(1)=0$, this gives
\[
 \lambda=\sum_n v^{|n-1|}F(n)=\sum_{k\ge1}v^{2k}f_k .
\]
Indeed the first term contributes $qv^3$, cancelling the second term's
$k=0$ contribution $q^2v^2(1+v^2)$. Combine equal $f_{\pm k}$.

\subsection{Frobenius identities}
Over $\F_2$, the spatial Laurent series of $g_2$ is
$G=1/(1+qA)$ with $A=x+x^{-1}+y+y^{-1}$. From $G=(1+qA)G^2$,
\[
\begin{array}{ll}
 h_{2m+1}=0,&h_{2m}=q(v^{2|m|}+h_m^2),\\
 b_{2m}=h_m^2,&b_{2m+1}=q(h_m^2+h_{m+1}^2).
\end{array}
\]
For $H(z)=\sum_{m\ge1}h_m^4z^m$ and $S(y)=\sum_{k\ge1}b_k^2 y^k$,
\[
 S(y)=q^2yv^4+(1+q^2(y+y^{-1}))H(y^2).
\]
In particular $S(v^2)=q^2v^6$. The remaining terms of $\lambda$ sum to
$v^4+v^4/(1+v^4)=q^2v^6$, so $\lambda=0$.

Iteration of the identity for $h_{2m}$, starting with the zero
value at odd indices, gives $h_m=v^m\sum_{i=1}^{\val(m)}q^{2^i-1}$ for $m>0$.
\section{Summing the axial correction}\label{sec:sum}
With the axial notation above, put
\[
 d_n=(g_3[n]-W_3[n])/8\bmod2,\qquad D=\sum_{n\ge1}d_n.
\]
The claimed reduction is
\begin{equation}\label{eq:chi32}
 \chi\equiv 2+\frac{6v}{1-5v}-W_3[0]+16D\pmod{32}.
\end{equation}
Indeed $g_3-W_3$ vanishes modulo four. Off the axes and the origin,
all orbits have size divisible by eight except the size-twelve orbits
of $(n,n,0)$. At such a point the difference vanishes modulo eight.
To see this, condition at zero and subtract the walk equation as above. The group generated by swapping axes one and two
and reversing axis three fixes the point. On the six neighbours its
orbits are three pairs. Thus the linear sum of differences vanishes
modulo eight. There is no invariant triple, so the even four-spin
differences multiplied by the even triple coefficient also cancel
modulo eight. This proves the claim. Now sum the walk counts and
use $6\cdot8\equiv16\bmod32$ on the axes.

\subsection{Evaluation by convolution}
Since $\lambda=0$ in \eqref{eq:square-source}, $E=K*F$ with $K(n)=v^{|n|}$.
Here $*$ is convolution on $\Z$. The earlier axial recurrence is
\[
 d_n+q(d_{n-1}+d_{n+1})
 =q^3\big(E(n)+E(-n)+v^2(M_{n-1}+M_{n+1})\big)\quad(n\ne0).
\]
In particular the term from the fixed plane is retained.
We have $d_0=\bar L$, where $L$ is the integer series defined earlier.
All spatial sums are finite at every order by distance from the sources.

The inverse kernel of the recurrence is $K$. The right side at zero
is zero by symmetry, so the missing source is $d_0$ at zero.
For $j>0$, $\sum_{n>0}(K(n-j)+K(n+j))=1+v^j$ in characteristic two.
The contribution of the $M$ terms to $D$ is thus
\[
 q^3v^2\sum_{j>0}(1+v^j)(M_{j-1}+M_{j+1})
 =q^2v^2\sum_{n>0}v^n M_n=\frac{q^3v^5}{1+v^4}.
\]
Indeed $M_0=0$. The square walk equation modulo four gives, for $n>0$,
\[
 M_n+q(M_{n-1}+M_{n+1})=q(h_n+v^{n+1}).
\]
This follows by subtracting the line equation from
$(1+3v^2)g_2[n]\equiv v(g_2[n-1]+g_2[n+1]+2g_2(n,1))\bmod4$
and dividing by $2(1+v^2)$. The half-line inverse $K(n-j)+K(n+j)$ vanishes at zero.
Summing it over $n>0$ with weight $v^n$ gives $jv^j$ by cancellation
of the two tails. Since $h_j=0$ at odd $j$, only the geometric sum
of $jv^{2j+1}$ remains.

For $E$, inversion uses $K*K=K\ind_{\rm even}$ by Frobenius.
In fact the coefficient at $2i$ is $K(i)^2$ and all other
coefficients vanish. The sum for the pair at $\pm j$ now gives
$1+\ind_{2\mid j}v^j$, since the tails beyond $j$ cancel and
the terms strictly between $-j$ and $j$ pair except for zero.
Hence its contribution is
\[
 q^3\sum_{j>0}(1+\ind_{2\mid j}v^j)
 \big[qv^2(h_{j-1}+h_{j+1})+qv^j f_j\big].
\]
Indeed $F(j)+F(-j)$ gives the bracket, using
$q(v^{j-1}+v^{j+1})=v^j$. The $h$ sum telescopes to $h_0=v$,
since the terms with the extra factor $v^j$ occur at even $j$ and
both adjacent $h$ entries then vanish. Write $r=v^2+v^4$,
$H(t)=\sum_{m\ge1}h_m^4t^m$ and $S(t)=\sum_{m\ge1}b_m^2 t^m$.
The preceding Frobenius identities give
\[
 S(v)=q^2v^5+(1+q)H(v^2),\qquad
 \sum_{j>0,\ 2\mid j}v^{2j} b_j^2=H(v^4).
\]
Put $J_i=q^4 H(v^{2i})=\sum_{a\ge1}
 (q^4v^{4+2i}/(1+v^{4+2i}))^{2^a}$ for $i=1,2$.
The second equality for $J_i$ follows by inserting the expression for
$h_m$ and summing over positive multiples of $2^a$. Adding the source at zero and the geometric sums gives
\begin{equation}\label{eq:axis}
\begin{aligned}
 D&=\bar L\,v/(1+v)+(1+q)J_1+J_2+D_0,\\
 D_0&=q^3\left(\frac{v^5}{1+v^4}+qv^3\right)\\
 &\quad+q^4\left(\frac{rv}{1+v}+\frac{v^3}{1+v^3}
     +\frac{rv^4}{1+v^4}+\frac{v^8}{1+v^8}+q^2v^5\right).
\end{aligned}
\end{equation}

\section{The return to the origin modulo 32}\label{sec:walk}
We now compute the remaining term $W_3[0]$ of \eqref{eq:chi32}.
Counting ordinary closed walks first makes the dependence on the
number of binary digits explicit.

\subsection{Separating walks that use all three axes}
Let $C_d(t)$ count ordinary walks returning to zero in $2n$ steps by
$t^n$. Write $E_j(t)=\sum_{\spop(n)=j} t^n$, where $\spop$ counts
ones in binary. We claim
\[
 C_3\equiv 3C_2-3C_1+1+
 16\big[t(E_1(t)-t)+E_3(t)\big]\pmod{32}.
\]
By inclusion and exclusion the difference from $3C_2-3C_1+1$
counts returns using all three axes. For positive counts $r_i$ of steps
in each positive direction, with sum $n$, the contribution is
\[
 \frac{(2n)!}{\prod_i (r_i!)^2},\qquad
 \text{valuation at two }=2\sum_i\spop(r_i)-\spop(n).
\]
For $\spop(n)=1$ or $\spop(n)\ge5$ the valuation is at least five.
There are three remaining cases.

\textbf{Two bits.} Only three powers of two with exactly one binary
carry survive, each contributing 16 modulo 32. They arise by splitting
one of the bits into two equal halves. Each splittable bit gives an odd
number of permutations, either three or one. This contributes exactly
when $n$ is odd.

\textbf{Three bits.} The three distinct powers of two have six
permutations, each with the same contribution of valuation three.
Their sum is 16 modulo 32.

\textbf{Four bits.} Only carry-free splits can contribute.
All three summands then differ, so the six permutations cancel modulo 32.

\subsection{From ordinary walks to the return kernel}
The nonbacktracking resolvent gives
\[
 W_3[0]=C_3(t)/(1+6X),\qquad
 t=Y/(1+6X)^2=v^2/(1+5v^2)^2 .
\]
Since $C_1(t)=(1-4t)^{-1/2}$,
\[
 \frac{C_1(t)}{1+6X}=(1+8X+32X^2)^{-1/2}
 \equiv1-4X+8X^2\pmod{32}.
\]
Higher terms vanish by the central binomial formula.
The coefficients of $C_2(t)$ are $\binom{2n}n^2$. They give
$C_2(t)\equiv1+4E_1(t)+16E_2(t)\bmod32$ since every odd square
is one modulo eight.

\subsection{The return kernel modulo 32}
Choose the integer lift $L=E_1(X^2)+E_1(X^3)$.
As $t\equiv Y+4Y^2\bmod8$, only the linear term of $E_1$ sees
this correction, giving $E_1(t)\equiv E_1(Y)+4Y^2\bmod8$. Also
\[
 E_1(Y)\equiv X+2L+4\big[E_1(X^6)+E_1(X^5)+E_1(X^7)\big]
 \pmod8 .
\]
Indeed in $(X+X^2)^{2^i}$ the endpoints sum over $i$ to
$X+2E_1(X^2)$. For $0<j<2^i$ the coefficient has valuation
$i-\val(j)$ since every binomial coefficient in row $2^i-1$ is odd.
The quarter and three-quarter terms therefore have coefficient four
modulo eight. The middle coefficient is two for $i=1$ and six modulo
eight for $i\ge2$, by the product
\[
 \binom{2^i}{2^{i-1}}=2\prod_{j=1}^{2^{i-1}-1}(1+2^{i-1}/j).
\]
Only $j=2^{i-2}$ changes the product modulo four for $i\ge2$.

\subsection{Simplifying the last digit}
For the moment work in characteristic two, suppressing bars. Write $\AS(u)=u^2+u$. Splitting
off the odd indices gives $\AS(E_j(Y))=Y E_{j-1}(Y)^2$ for $j\ge1$,
where $E_0=1$. Since $\AS(L)=c$ and $\AS(X)=Y$, we obtain
\[
 E_1(Y)=X,\quad E_2(Y)=L+X^2,\quad
 E_3(Y)=X E_2(Y)+E_1(X^4)+E_1(X^5).
\]
For the last identity apply $\AS$ to $E_3(Y)+X E_2(Y)$ to get
$X^3Y$, then use the zero constant coefficients.
Substitution into the preceding return formula gives
\begin{equation}\label{eq:return}
 \begin{aligned}
 W_3[0]&\equiv W_0+\frac{24L}{1+6X}+16\Phi\pmod{32},\\
 W_0&=\frac{4+12X}{1+6X}-3(1-4X+8X^2),\\
 \Phi&=E_1(X^7)+XL+c\qquad\text{in }\F_2[[v]] .
 \end{aligned}
\end{equation}
Indeed before simplification the last digit $\Phi$ is
\[
 XY+E_1(X^6)+E_1(X^5)+E_1(X^7)+E_2(Y)+E_3(Y).
\]
Use $E_1(X^4)+E_1(X^6)=L^2$ to obtain \eqref{eq:return}.

\section{Recovering a noncyclic extension from the carry}\label{sec:carry}
The calculation so far takes place in a ring of power series modulo
$32$. We now pass to fields. The first nonperiodic digit gives an
elliptic field. To enlarge it we must recover two generators separately
from a single coefficient series. The nonconstant multiplier of $J_1$
in \eqref{eq:axis} will allow us to do this.
Assume the $f$ of Theorem~\ref{cubic} is algebraic. Put
$E=\overline{\Q}(v,f)$. Polynomial relations of bounded bidegree
descend by rational linear algebra on Taylor coefficients. Any rank
is witnessed by finitely many rows. Extending the algebraically closed
constant field to $\C$ preserves the field degree and geometric genus.

\subsection{A power in the field}
We first show that $\chi^m\in E$ for some positive integer $m$.
Only the case $f=\eta=\chi'/\chi$ requires proof. Since
$\chi\in1+v\Z[[v]]$, at every prime $p$,
\[
 p\log\chi(v)-\log\chi(v^p)\in pv\Z_p[[v]].
\]
Indeed $\chi(v)^p/\chi(v^p)$ is one modulo $p$ and the formal
logarithm preserves the indicated divisibility, also for $p=2$.
Applying $v\partial_v/p$ shows that the coefficients $a_n$ of $v\eta$
satisfy $a_{pn}-a_n\in p^{1+\nu_p(n)}\Z_p$ for $n\ge1$.
These are the Gauss congruences. Since $\eta$ is algebraic with rational
Taylor coefficients, \cite[Corollary 1 at zero]{DR} gives a nonzero
algebraic solution of $y'=\eta y$. At this ordinary point it is a
constant multiple of $\chi$. By descent $\chi$ is algebraic over
$\overline{\Q}(v)$. Its norm from $E(\chi)$ to $E$ has logarithmic
derivative $m\eta$, where $m=[E(\chi):E]$, because derivation commutes
with the embeddings in characteristic zero. The quotient of the norm
by $\chi^m$ is therefore a nonzero constant in $\overline{\Q}$.

\subsection{The coefficient valuation}
Choose a place of $\overline{\Q}$ above two, normalized by $\val(2)=1$.
On the ring of series whose coefficients belong to one number field
and have valuations bounded below, take the minimum coefficient
valuation. This is attained by discreteness, and multiplicativity
follows by scaling both series and multiplying their nonzero reductions.
One may enlarge the number field for any finite calculation. Pass to
fractions and restrict to $E$, which is possible since $f$ has integral
coefficients. The residue field $E_0$ embeds into
$\overline{\F}_2((v))$ by the scaled quotient construction. It contains
$\overline{\F}_2(v)$ with $v$ still indeterminate. Every independent
set over this base lifts to one independent over $\overline{\Q}(v)$
by scaling a putative relation to minimum coefficient valuation zero
and reducing. Hence the residue extension is finite.

\subsection{Lifting the first nonperiodic digit}
Put $R=1+6v/(1-v)$. Since $\chi\equiv R\bmod8$ by Theorem~\ref{dim}, the following element of $E$ recovers $\chi$ modulo 32,
even when $m$ is even.
\[
 F_m=R+\frac Rm\big((\chi/R)^m-1\big)\equiv\chi\pmod{32}.
\]
Indeed $\val(\binom mj/m)\ge-\val(j)$, and $3j-\val(j)\ge5$
for $j\ge2$. From \eqref{eq:chi32} and \eqref{eq:return},
\[
 B=-\frac{1+6X}{24}\left(F_m-2-\frac{6v}{1-5v}+W_0\right)
 \equiv L+2(D+\Phi)\pmod4 .
\]
Here the division by $24$ costs exactly three bits of precision,
and $16/24=2/3\equiv2\bmod4$. Write $T=\overline{(L^2+L-c)/2}$,
which is defined because $\AS(\bar L)=\bar c$.
In particular $\bar L\in E_0$. Set $k=v/(1+v)$ and $d=k^2+k^3$
in characteristic two. Since $\bar X=k^2$ and $\bar c=d^2$, the element
$y=\bar L+d$ satisfies $\AS(y)=d$ and $y^2=\bar L$. Write
\[
 r=\frac{k^5(1+k)^2}{1+k+k^2},\qquad h=k^3(1+k).
\]
The lacunary sums in \eqref{eq:axis} give $\AS(J_1)=r^4$ and $\AS(J_2)=h^8$
by cancellation of all but their first terms. Since $h+d=\AS(k^2)$,
$J_2$ differs from $y$ by a rational function. Here we use
$\AS(u+u^2+u^4)=u+u^8$.

\subsection{Separating the two new generators}
Reducing $(B^2+B-c)/2$ gives $T+D+\Phi\in E_0$. Write
$Z=T+E_1(\bar X^7)$ and suppress bars in characteristic two.
By \eqref{eq:axis} and \eqref{eq:return} the terms other than $Z+(1+q)J_1$ are
$kL+J_2+D_0+XL+c$, which all belong to $E_0$. Subtraction gives
\[
 A=Z+(1+q)J_1\in E_0 .
\]
Put $a=X^2$ and $b=X^3$.
Pairing distinct terms in the integer square of $L$ gives
\[
 T=L-c+E_2(a)+E_2(b)+E_1(a)E_1(b).
\]
To expand the last step put $P=E_1(a)$ and $Q=E_1(b)$.
Then $\AS(PQ)=aQ+bP+ab$ and $\AS(E_2(a))=a(P+a)$,
with the corresponding identity for $b$. Since $a+b=c$, this gives
$\AS(T)=cL+ab$. Hence
\[
 \AS(Z)=cL+X^5+X^7=(dy+k^5+k^7)^2.
\]

It is important that the coefficient of $J_1$ in $A$ is nonconstant.
Set $u=1+q$. Then
\[
 \AS(A)-\AS(Z)-u^2r^4=(u^2+u)J_1.
\]
The left side lies in $E_0$ by the formula for $\AS(Z)$, and
$u^2+u\ne0$. We have recovered $J_1$ and then $Z$ separately.
Consequently $j=J_1+r+r^2$ and $z=Z+dy+k^5+k^7$ lie in $E_0$ and
\[
 \AS(y)=d,\qquad \AS(j)=r,\qquad \AS(z)=dy+k^5+k^7.
\]

\section{Degree and genus}\label{sec:genus}
Let $K=\overline{\F}_2(k,y)$, now using $K$ as a field symbol, and
let $H=K(j,z)$. We give the genus calculation, including the
ramification at infinity. We use the Artin--Schreier formula
\cite[Proposition 3.7.8]{St}. For a quadratic equation $\AS(u)=f$
whose poles all have odd orders $m_i$,
$2g'-2=2(2g-2)+\sum_i(m_i+1)$ over algebraically closed constants.
An odd pole also rules out a root in the base field.

The unique pole of $d$ is at infinity of order three, so $K$ has
genus one. Its place $P$ above infinity gives $k,y$ pole orders
two and three. Over $\overline{\F}_2(k)$ the functions $r$ and $r+d$
each have a pole of order five at infinity and simple poles at both
primitive cube roots of unity. Thus the three quadratic subfields of
$K(j)$ over the rational base have genera $1,4,4$.

For any Klein four cover the genera of the three intermediate
quadratic fields sum to the genus of the top field plus twice the base
genus. Indeed Hilbert's different formula at each point sums over the
nonidentity elements of its stabilizer. The three subgroups of order
two partition the nonidentity elements, so the degrees of the three
differents from the top add to the full different degree. Applying
Riemann--Hurwitz proves the identity. It gives $g(K(j))=9$.

\subsection{Three quadratic extensions of the elliptic field}
Replace $z$ by $z'=z+k^2 y+k^3$. The resulting equation is
\[
 \AS(z')=(k^3+k^4)y+k^5+k^3.
\]
The only pole of the right side is at $P$ of order eleven.
The function $r$ has pole order ten there, and four simple poles
above the two primitive cube roots, since both finite points split in
$K$ over the algebraically closed constants. Thus the equations for
$j,z',j+z'$ all have odd poles and are nontrivial over $K$.
Their compositum $H$ has degree four over $K$ and eight over
$\overline{\F}_2(v)$.

\Needspace{15\baselineskip}
The pole of order eleven persists in the sum of the two right
sides, and all four simple poles remain. The three intermediate
genera can now be read off as follows.
\[
\begin{array}{lcl}
\toprule
\text{Intermediate field} & \text{Genus} & \text{Calculation}\\
\midrule
K(j)    &9 & 1+4+4\\
K(z')   &7 & 1+(11+1)/2\\
K(j+z') &11& 1+\big((11+1)+4(1+1)\big)/2\\
\bottomrule
\end{array}
\]
Applying the Klein four identity over the elliptic field $K$ gives
\[
 g(H)=9+7+11-2=25 .
\]
The map fixing $j,k$ and taking $y\mapsto y+1$, $z\mapsto z+y$
preserves the equations. Its square sends $z$ to $z+1$. It commutes
with $j\mapsto j+1$, giving the claimed $C_4\times C_2$ group.

\subsection{Transfer to characteristic zero}
The residue basis argument gives
$[E:\overline{\Q}(v)]\ge[E_0:\overline{\F}_2(v)]\ge8$.
Also $g(E_0)\ge25$ by Riemann--Hurwitz on the maximal separable
subextension of $E_0/H$. Any remaining purely inseparable extension
preserves genus. Indeed in one variable over perfect constants it is
an inverse Frobenius twist, since the index of the subfield of
$p$-th powers is $p$ and a purely inseparable extension of degree
$p^a$ lies in the field of $p^a$-th roots.

The valuation is a constant reduction, since the residue has
transcendence degree one over the residue of the constants. The full
constant field of $E$ is $\overline{\Q}$. The genus inequality for one
constant reduction \cite[(5.3)]{Kuh} gives
\[
 1-g(E)\le d_0 e_0 r_0(1-g(E_0)),
\]
where the defect, ramification index and constant field degree
$d_0,e_0,r_0$ are at least one. Thus $g(E)\ge25$. Finally an integral
curve of bidegree $(a,b)$ in $\mathbb P^1\times\mathbb P^1$ has
arithmetic genus $(a-1)(b-1)$ and normalization cannot increase genus.
This proves Theorem~\ref{cubic}.\qed

\section{Scope and finite checks}
The number of constant-term variables in Theorem~\ref{auto} may grow
with $r$. We obtain no single diagonal representation in characteristic
zero. The cubic calculation would require further independent residue
extensions of unbounded degree to prove transcendence by this method.

For a finite check one can expand \eqref{eq:chi32}, \eqref{eq:axis} and \eqref{eq:return} by truncating in $v$.
The factors $E_j(u)$ are the coefficients of $s^j$ in
$\prod_{i\ge0}(1+s u^{2^i})$ for $j>0$. The first 32 nonconstant
coefficients agree modulo 32 with \cite{FA}. The walk identities and
the Artin--Schreier calculations were also checked internally through
degree 128. Direct conditional spin expansion in dimensions two and three,
without the orbit reductions, checks the four-spin transfer through
order eight for $-4\le n\le4$. These comparisons play no role in
the proofs.

\section*{Disclosure of AI assistance}
A generative AI tool (AI) assisted with the mathematical arguments,
literature review, computational checks and preparation of the manuscript.

\end{document}